\documentclass{amsart}

\usepackage{amssymb}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\hypersetup{
  pdftitle={Signed domino tilings and the ADE classification},
  pdfauthor={Junnosuke Koizumi},
  pdfsubject={The Jacobi symbol, Cartesian products of graphs, and Dynkin diagrams},
  pdfkeywords={domino tilings, perfect matchings, Jacobi symbol, Dynkin diagrams, Chebyshev polynomials}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\jac}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\sjac}[2]{\bigl(\tfrac{#1}{#2}\bigr)}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\board}{G\mathbin{\square} A_{n-1}}

\newcommand{\diagA}{%
  \begin{tikzpicture}[baseline=-2.4pt,x=11pt,y=11pt]
    \draw (0,0) -- (1,0) (3.2,0) -- (4.2,0);
    \node[inner sep=0pt] at (2.1,0) {$\cdots$};
    \foreach \x in {0,1,3.2,4.2} \fill (\x,0) circle (1.45pt);
  \end{tikzpicture}}
\newcommand{\diagD}{%
  \begin{tikzpicture}[baseline=-2.4pt,x=11pt,y=11pt]
    \draw (0,0) -- (1,0) (3.2,0) -- (4.2,0);
    \node[inner sep=0pt] at (2.1,0) {$\cdots$};
    \draw (5.05,.72) -- (4.2,0) -- (5.05,-.72);
    \foreach \x in {0,1,3.2,4.2} \fill (\x,0) circle (1.45pt);
    \fill (5.05,.72) circle (1.45pt) (5.05,-.72) circle (1.45pt);
  \end{tikzpicture}}
\newcommand{\diagE}[1]{%
  \begin{tikzpicture}[baseline=-5.5pt,x=11pt,y=11pt]
    \draw (0,0) -- (#1,0);
    \draw (2,0) -- (2,-1);
    \foreach \i in {0,...,#1} \fill (\i,0) circle (1.45pt);
    \fill (2,-1) circle (1.45pt);
  \end{tikzpicture}}

\definecolor{groundfill}{RGB}{242,245,250}
\definecolor{groundedge}{RGB}{168,179,194}
\definecolor{skel}{RGB}{192,200,210}
\definecolor{projline}{RGB}{176,186,200}
\definecolor{domH}{RGB}{24,114,142}
\definecolor{domV}{RGB}{198,84,56}

\tikzset{
  d5iso/.style={
    x={(0.485cm, 0.279cm)},
    y={(-0.558cm, 0.242cm)},
    z={(0cm, 0.640cm)}
  }
}

\newcommand{\defineDfive}{%
  \def\zA{1.46}%
  \def\zB{2.41}%
  \def\zC{3.36}%
  \def\zD{4.31}%
  \foreach \k/\zk in {0/0, 1/\zA, 2/\zB, 3/\zC, 4/\zD}{
    \coordinate (p1-\k) at (0.00,   0.00, \zk);
    \coordinate (p2-\k) at (1.50,   0.00, \zk);
    \coordinate (p3-\k) at (3.00,   0.00, \zk);
    \coordinate (p4-\k) at (3.75,   1.299, \zk);
    \coordinate (p5-\k) at (3.75,  -1.299, \zk);
  }%
}
\newcommand{\drawDfiveBase}{%
  \fill[groundfill, draw=groundedge, line width=0.55pt, rounded corners=2pt]
    (-0.58,-1.78,0) -- (4.38,-1.78,0) -- (4.38,1.78,0) -- (-0.58,1.78,0) -- cycle;
  \foreach \i in {1,...,5}{
    \draw[projline, densely dotted, line width=0.65pt] (p\i-0) -- (p\i-1);
  }
  \draw[black!82, line width=1.15pt]
    (p1-0) -- (p2-0) -- (p3-0) -- (p4-0) (p3-0) -- (p5-0);
  \foreach \i in {1,...,5}{
    \fill[black!85] (p\i-0) circle (2.0pt);
  }
  \node[black!78, font=\footnotesize] at (0.05,-1.28,0) {$D_5$};
  \foreach \i in {4,3,5,2,1}{
    \draw[skel, line width=0.52pt] (p\i-1) -- (p\i-4);
  }
  \foreach \k in {1,2,3,4}{
    \draw[skel, line width=0.52pt]
      (p1-\k) -- (p2-\k) -- (p3-\k) -- (p4-\k) (p3-\k) -- (p5-\k);
  }
}
\newcommand{\boldDom}[3]{%
  \draw[white, line width=4.5pt, line cap=round] (#2) -- (#3);
  \draw[#1, line width=2.25pt, line cap=round] (#2) -- (#3);
}
\newcommand{\drawDfiveVerts}{%
  \foreach \k in {1,2,3,4}{
    \foreach \i in {4,3,5,2,1}{
      \pgfmathtruncatemacro{\vpar}{ifthenelse(\i==1 || \i==3, 0, 1)}
      \pgfmathtruncatemacro{\isblack}{mod(\vpar + \k + 1, 2)}
      \ifnum\isblack=0
        \fill[black] (p\i-\k) circle (2.05pt);
      \else
        \fill[white, draw=black, line width=0.78pt] (p\i-\k) circle (2.05pt);
      \fi
    }
  }
}

\title{Signed domino tilings and the ADE classification}
\author{Junnosuke Koizumi}
\date{}

\begin{document}

\begin{abstract}
Kamio, Koizumi, and Nakazawa expressed the Jacobi symbol as a signed count
of domino tilings of a rectangle of even height. Generalizing the horizontal
path of the rectangle to an arbitrary finite, connected, simple bipartite
graph $G$, we consider the Cartesian product $\board$ for odd $n\ge 1$ and
define a signed count $Z_G(n)$ of its perfect matchings relative to the
all-vertical matching. We prove that the sequence $(Z_G(n))$ over all
positive odd $n$ is bounded if and only if $G$ is a simply laced Dynkin
diagram of finite type ($A_\ell$, $D_\ell$, $E_6$, $E_7$, or $E_8$), and we
evaluate $Z_G(n)$ explicitly in every case. We also compute the signed count
for the affine Dynkin diagram $\widetilde E_8$.
\end{abstract}

\maketitle
\enlargethispage{-\baselineskip}

\section{Introduction}

In 1848, Eisenstein~\cite{Eis48} gave an analytic proof of quadratic
reciprocity based on the trigonometric product formula for the Legendre
symbol: for distinct odd primes $p$ and $q$,
\begin{equation}\label{eq:eisenstein}
  \jac{q}{p}
  = 4^{\frac{p-1}{2}\,\frac{q-1}{2}}
    \prod_{j=1}^{(p-1)/2}\prod_{k=1}^{(q-1)/2}
    \left(\cos^2\frac{2\pi j}{p}-\cos^2\frac{2\pi k}{q}\right).
\end{equation}
More than a century later, Kasteleyn~\cite{Kas61} and
Temperley--Fisher~\cite{TF61} independently proved that for positive odd
integers $m$ and $n$, the number $k_{m-1,n-1}$ of domino tilings of an
$(m-1)\times(n-1)$ rectangle is given by
\begin{equation}\label{eq:ktf}
  k_{m-1,n-1}
  = 4^{\frac{m-1}{2}\,\frac{n-1}{2}}
    \prod_{j=1}^{(m-1)/2}\prod_{k=1}^{(n-1)/2}
    \left(\cos^2\frac{2\pi j}{m}+\cos^2\frac{2\pi k}{n}\right).
\end{equation}
Motivated by the striking similarity between \eqref{eq:eisenstein} and
\eqref{eq:ktf}---which differ only by the sign between the squared
cosines---Kamio, Koizumi, and Nakazawa~\cite{KKN24} discovered a signed
domino-tiling interpretation of the Jacobi symbol.

Consider an $(m-1)\times(n-1)$ rectangle with $m\ge 1$ and $n\ge 1$ odd, and
let $h(T)$ denote the number of horizontal dominoes in a domino tiling $T$.
Since the rectangle has evenly many rows, there are equally many squares in
the odd-numbered rows and in the even-numbered rows. Every vertical domino
covers one square of each parity, so the odd and even rows contain the same
number of horizontal dominoes; in particular, $h(T)$ is always even. Using
the standard convention $\sjac{a}{1}=1$ for the Jacobi symbol, their main
result reads as follows.

\begin{theorem}[Kamio--Koizumi--Nakazawa {\cite[Theorem~1.1]{KKN24}}]
\label{thm:kkn}
For positive integers $m$ and $n$ with $n$ odd, the signed sum over all
domino tilings $T$ of the $(m-1)\times(n-1)$ rectangle is
\begin{equation}\label{eq:kkn}
  \sum_T (-1)^{h(T)/2}
  = \begin{cases}
      \jac{m}{n}   & \text{if $m$ is odd},\\[4pt]
      \jac{m/2}{n} & \text{if $m$ is even}.
    \end{cases}
\end{equation}
\end{theorem}

For example, when $m=5$ and $n=3$, the five domino tilings of the $4\times 2$
rectangle have $h(T)=0,2,2,2,4$, contributing signs $+1,-1,-1,-1,+1$:
\[
\begin{tikzpicture}[x=3.6mm,y=3.6mm,baseline=(current bounding box.center)]
  \foreach \k/\s in {0/+1,1/-1,2/-1,3/-1,4/+1}{
    \begin{scope}[shift={({5.0*\k},0)}]
      \draw[line width=.62pt] (0,0) rectangle (4,2);
      \ifcase\k
        \foreach \i in {1,2,3} \draw (\i,0)--(\i,2);
      \or
        \draw (2,0)--(2,2) (3,0)--(3,2) (0,1)--(2,1);
      \or
        \draw (1,0)--(1,2) (3,0)--(3,2) (1,1)--(3,1);
      \or
        \draw (1,0)--(1,2) (2,0)--(2,2) (2,1)--(4,1);
      \or
        \draw (2,0)--(2,2) (0,1)--(4,1);
      \fi
      \node[below=1.5pt,inner sep=1.4pt] at (2,0) {$\s$};
    \end{scope}
  }
\end{tikzpicture}
\]
Their sum is $-1=\sjac{5}{3}$. When both $m$ and $n$ are odd, transposing the
rectangle maps $h(T)$ to $\frac{(m-1)(n-1)}{2}-h(T)$, multiplying each sign
by $(-1)^{(m-1)(n-1)/4}$ and immediately yielding quadratic reciprocity:
\[
  \jac{m}{n} = (-1)^{\frac{m-1}{2}\frac{n-1}{2}}\jac{n}{m}.
\]

A remarkable feature of Theorem~\ref{thm:kkn} is the degree of cancellation:
although the total number of domino tilings grows exponentially with the
height $n-1$, the signed sum remains in $\{-1,0,1\}$ for every odd $n$. The
purpose of this paper is to ask how much of this cancellation persists when
the horizontal path of the rectangle is replaced by an arbitrary graph.

Let $A_k$ denote the path graph on $k$ vertices (so that $A_{m-1}\mathbin{\square} A_{n-1}$
is the $(m-1)\times(n-1)$ grid graph). Let $G$ be a finite, connected, simple
bipartite graph, and let $n=2t+1$ be a positive odd integer. Consider the
Cartesian product $\board$, obtained by stacking $2t$ copies of $G$ and
joining corresponding vertices in consecutive layers. We refer to edges
within a layer as \emph{horizontal} and edges between consecutive layers as
\emph{vertical}; a domino tiling of $\board$ is simply a perfect matching.
For $n=1$ (the empty graph), there is a unique empty matching.

To assign signs to perfect matchings of $\board$, fix a proper $2$-coloring
of $G$ into black and white vertices, and extend it to $\board$ by reversing
the colors in each successive layer. Even when the two color classes of $G$
have different sizes, every consecutive pair of layers $\{2i-1,2i\}$ contains
equally many black and white vertices. Let $V_+$ and $V_-$ be the sets of
black and white vertices of $\board$, respectively. Then the \emph{all-vertical
matching} $T_0$, which pairs $(v,2i-1)$ with $(v,2i)$ for all $v\in V(G)$ and
$1\le i\le t$, defines a bijection $T_0\colon V_+\to V_-$. Every perfect
matching $T$ of $\board$ likewise defines a bijection $T\colon V_+\to V_-$,
so $T_0^{-1}T$ is a permutation of $V_+$. We define
\[
  \eps(T) = \sgn(T_0^{-1}T),
  \qquad
  Z_G(n) = \sum_T \eps(T),
\]
where the sum runs over all perfect matchings $T$ of $\board$, with
$Z_G(1)=1$.

Equivalently, the multigraph union $T\cup T_0$ decomposes into
vertex-disjoint alternating cycles of even lengths $2j_1,\dots,2j_c$, where
edges common to $T$ and $T_0$ are counted as $2$-cycles. Each cycle of length
$2j$ corresponds to a $j$-cycle in the permutation $T_0^{-1}T$ and therefore
contributes $(-1)^{j-1}$ to $\eps(T)$. This description shows in particular
that $\eps(T)$ is independent of the choice of $2$-coloring of $G$; see
Figure~\ref{fig:d5} for an illustration on $D_5\mathbin{\square} A_4$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[d5iso]
  \defineDfive
  \drawDfiveBase
  \foreach \i in {4,3,5,2,1}{
    \boldDom{domV}{p\i-1}{p\i-2}
    \boldDom{domV}{p\i-3}{p\i-4}
  }
  \drawDfiveVerts
  \foreach \k in {1,2,3,4}{
    \node[left=7pt, black!55, font=\scriptsize] at (p1-\k) {$\k$};
  }
  \node[below=5pt, font=\footnotesize] at (current bounding box.south)
    {All-vertical matching $T_0$};
\end{tikzpicture}
\hspace{1.2em}
\begin{tikzpicture}[d5iso]
  \defineDfive
  \drawDfiveBase
  \boldDom{domH}{p3-3}{p4-3}
  \boldDom{domH}{p3-4}{p4-4}
  \boldDom{domV}{p4-1}{p4-2}
  \boldDom{domV}{p5-3}{p5-4}
  \boldDom{domH}{p3-1}{p5-1}
  \boldDom{domH}{p3-2}{p5-2}
  \boldDom{domV}{p2-2}{p2-3}
  \boldDom{domH}{p1-1}{p2-1}
  \boldDom{domH}{p1-4}{p2-4}
  \boldDom{domV}{p1-2}{p1-3}
  \drawDfiveVerts
  \node[below=5pt, font=\footnotesize] at (current bounding box.south)
    {A perfect matching $T$ ($\eps(T)=-1$)};
\end{tikzpicture}
\caption{Two perfect matchings of $D_5\mathbin{\square} A_4$ (horizontal
edges in teal, vertical edges in terracotta), shown stacked above the base
graph $D_5$ with alternating $2$-coloring by layer. Superimposing $T$ on
$T_0$ produces alternating cycles of lengths $8,4,4,2,2$, so
$\eps(T)=(-1)^{3+1+1}=-1$.}\label{fig:d5}
\end{figure}

\begin{remark}
On a rectangle $A_{m-1}\mathbin{\square} A_{n-1}$, flipping a $2\times 2$
pair of parallel dominoes multiplies $T_0^{-1}T$ by a transposition and
changes $h(T)$ by $\pm 2$, so both $\eps(T)$ and $(-1)^{h(T)/2}$ reverse
sign. Since they agree on $T_0$, flip connectivity of rectangular domino
tilings~\cite[Lemma~2.1]{KKN24} implies that $\eps(T)=(-1)^{h(T)/2}$ for
every tiling $T$. On a general bipartite graph $G$, however, the two signs
can differ: for $G=C_4$ (the $4$-cycle) and $n=3$, taking the two distinct
horizontal perfect matchings in the two layers gives $h(T)=4$, whereas
$T\cup T_0$ is a single $8$-cycle, so $\eps(T)=-1\neq (-1)^{h(T)/2}$.
\end{remark}

\begin{example}
Let $G=D_4$ be the $3$-leaf star and take $n=3$ (two layers). Besides the
all-vertical matching $T_0$, any perfect matching of $D_4\mathbin{\square} A_2$
must pick one of the three edges horizontally in both layers and cover the
two remaining vertices vertically. Each of these three matchings differs from
$T_0$ by a single $4$-cycle, so $\eps(T)=-1$ and hence
$Z_{D_4}(3)=1-3=-2$.
\end{example}

Even on $D_4$, the signed count already leaves $\{-1,0,1\}$. Nevertheless,
it stays bounded as the number of layers grows. Our main theorem characterizes
precisely when $Z_G(n)$ remains bounded for all odd $n$ and evaluates the sum
in every such case.

\begin{theorem}\label{thm:main}
Let $G$ be a finite, connected, simple bipartite graph. The sequence
$(Z_G(n))_{n\ge 1,\,2\nmid n}$ is bounded if and only if $G$ is a simply
laced Dynkin diagram of finite type, namely $A_\ell$ ($\ell\ge 1$), $D_\ell$
($\ell\ge 4$), $E_6$, $E_7$, or $E_8$. For each of these diagrams, the value
of $Z_G(n)$ for every positive odd integer $n$ is given in
Table~\ref{tab:ade}.
\end{theorem}

\begin{table}[htbp]
\caption{Values of $Z_G(n)$ for simply laced Dynkin diagrams $G$ and positive
odd integers $n$. The subscript denotes the number of vertices, and
$d=\gcd(m,n)$.}\label{tab:ade}
\centering
\begin{tabular}{@{}lcl@{}}
\toprule
Type & Diagram & $Z_G(n)$\\
\midrule
$A_{m-1}$ ($m\ge 2$) & \diagA &
  $\begin{cases}
     \sjac{m}{n}   & \text{if $m$ is odd},\\[3pt]
     \sjac{m/2}{n} & \text{if $m$ is even}
   \end{cases}$\\
\addlinespace[7pt]
$D_{m+1}$ ($m\ge 3$) & \diagD &
  $2^{(d-1)/2}
   \begin{cases}
     \sjac{2}{d}   & \text{if $m$ is odd},\\[3pt]
     \sjac{2}{n/d} & \text{if $m$ is even}
   \end{cases}$\\
\addlinespace[7pt]
$E_6$ & \diagE{4} & $\sjac{3}{n}$\\
\addlinespace[7pt]
$E_7$ & \diagE{5} & $\begin{cases}-8 & \text{if } 9\mid n,\\ 1 & \text{otherwise}\end{cases}$\\
\addlinespace[7pt]
$E_8$ & \diagE{6} & $\begin{cases}16 & \text{if } 15\mid n,\\ 1 & \text{otherwise}\end{cases}$\\
\bottomrule
\end{tabular}
\end{table}

Comparing the first two rows of Table~\ref{tab:ade} reveals a striking
contrast between types $A$ and $D$: whenever $d=\gcd(m,n)>1$, the rectangular
sum $Z_{A_{m-1}}(n)$ vanishes, whereas $Z_{D_{m+1}}(n)$ never vanishes and
recovers $d$ directly through $\abs{Z_{D_{m+1}}(n)}=2^{(d-1)/2}$ (for
instance, $Z_{A_4}(5)=0$ while $Z_{D_6}(5)=-4$).

As an immediate consequence of Theorem~\ref{thm:main}, we can also classify
all base graphs that exhibit the same $\{-1,0,1\}$ bound as rectangles.

\begin{corollary}\label{cor:unit}
Let $G$ be a finite, connected, simple bipartite graph. Then
$\abs{Z_G(n)}\le 1$ for every positive odd integer $n$ if and only if $G$ is
one of
\[
  A_\ell\ (\ell\ge 1), \qquad D_{2^a+1}\ (a\ge 2), \qquad E_6.
\]
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:main}, $G$ must be a simply laced Dynkin diagram, so it
suffices to inspect Table~\ref{tab:ade}. Types $A_\ell$ and $E_6$ always
satisfy $\abs{Z_G(n)}\le 1$, whereas $E_7$ and $E_8$ fail at $n=9$ and
$n=15$, respectively. For $D_{m+1}$ ($m\ge 3$), the condition
$2^{(\gcd(m,n)-1)/2}\le 1$ holds for all odd $n$ if and only if $m$ has no
odd prime divisor, that is, $m=2^a$ with $a\ge 2$.
\end{proof}

\subsection*{Organization of the paper}
In Section~\ref{sec:products}, we derive two product formulas for $Z_G(n)$ by
computing the determinant of the weighted adjacency matrix of $\board$ in two
ways. Section~\ref{sec:ade} uses the spectral product formula together with
simultaneous Diophantine approximation and Smith's classification of graphs
of spectral radius less than $2$ to prove the boundedness criterion in
Theorem~\ref{thm:main}. Sections~\ref{sec:ad} and~\ref{sec:e} evaluate
$Z_G(n)$ for types $A$, $D$, and $E_6,E_7,E_8$, completing the proof of
Theorem~\ref{thm:main}. Finally, Section~\ref{sec:affine} computes
$Z_{\widetilde E_8}(n)$ for the affine diagram $\widetilde E_8$ to illustrate
how boundedness breaks down at the spectral threshold $2$.

\section{Product formulas for the signed count}\label{sec:products}

Let $G$ be a finite, connected, simple bipartite graph on $r$ vertices, with
adjacency matrix $B$ and characteristic polynomial $P_G(x)=\det(xI_r-B)$.

It will be convenient to work with the normalized Chebyshev polynomials
$u_k(x)$ and $v_k(x)$ defined by
\begin{align}
  u_0(x)&=0, & u_1(x)&=1, & u_{k+1}(x)&=x\,u_k(x)-u_{k-1}(x),\label{eq:cheb-u}\\
  v_0(x)&=2, & v_1(x)&=x, & v_{k+1}(x)&=x\,v_k(x)-v_{k-1}(x).\label{eq:cheb-v}
\end{align}
In terms of the classical Chebyshev polynomials $U_k$ and $T_k$ of the second
and first kinds, these are $u_k(x)=U_{k-1}(x/2)$ (for $k\ge 1$) and
$v_k(x)=2T_k(x/2)$, so that
\begin{equation}\label{eq:trig}
  u_k(2\cos\theta)=\frac{\sin(k\theta)}{\sin\theta},
  \qquad
  v_k(2\cos\theta)=2\cos(k\theta).
\end{equation}
Expanding the characteristic determinant of $A_{k-1}$ at an endpoint shows
that $P_{A_{k-1}}(x)=u_k(x)$ for every $k\ge 1$ (with $P_{A_0}=u_1=1$).

Fix a positive odd integer $n=2t+1$ and set
\[
  x_j = 2\cos\frac{\pi j}{n}, \qquad 1\le j\le t.
\]
By \eqref{eq:trig}, the eigenvalues of the path $A_{2t}$ are precisely the
pairs $\pm x_1,\dots,\pm x_t$, so
$u_n(x)=\prod_{j=1}^t(x^2-x_j^2)$. Since $u_{2t+1}(0)=(-1)^t$ by
\eqref{eq:cheb-u} and each $x_j$ is positive, evaluating at $x=0$ gives
\begin{equation}\label{eq:xprod}
  \prod_{j=1}^t x_j = 1.
\end{equation}

\begin{proposition}\label{prop:prod}
For every positive odd integer $n=2t+1$,
\begin{equation}\label{eq:products}
  Z_G(n) = \prod_{j=1}^t P_G(x_j),
  \qquad
  \abs{Z_G(n)}^2 = \prod_{\lambda}\abs{u_n(\lambda)},
\end{equation}
where $\lambda$ runs over the eigenvalues of $B$ counted with multiplicity.
\end{proposition}

\begin{proof}
For $n=1$, the first product is empty and every factor in the second is
$u_1(\lambda)=1$, so both identities follow from $Z_G(1)=1$.
Assume now that $t\ge 1$. Introduce an indeterminate $z$ weighting
horizontal edges and set
\[
  Z(z) = \sum_T \eps(T)\,z^{h(T)},
\]
where $h(T)$ is the number of horizontal edges in a perfect matching $T$ of
$\board$. Note that $Z(0)=1$, since $T_0$ is the unique all-vertical
matching.

Let $M(z)$ be the $rt\times rt$ weighted biadjacency matrix of $\board$ whose
rows are indexed by the black vertices $V_+$, whose columns are indexed by
the white vertices $V_-$ ordered as the images of the rows under $T_0$, and
whose $(u,v)$-entry is $1$ if $\{u,v\}$ is a vertical edge, $z$ if $\{u,v\}$
is a horizontal edge, and $0$ otherwise. In the Leibniz expansion of
$\det M(z)$, the nonzero terms correspond bijectively to the perfect
matchings $T$ of $\board$, and each contributes
$\sgn(T_0^{-1}T)\,z^{h(T)}=\eps(T)\,z^{h(T)}$. Hence $\det M(z)=Z(z)$.

Now consider the full weighted adjacency matrix $H(z)$ of $\board$. Ordering
the vertices by color (with $V_-$ ordered via $T_0$) or by layer expresses
$H(z)$ in two ways, up to simultaneous row and column permutations:
\[
  \begin{pmatrix} 0 & M(z) \\ M(z)^{\mathsf T} & 0 \end{pmatrix}
  \qquad\text{and}\qquad
  L\otimes I_r + I_{2t}\otimes zB,
\]
where $L$ is the adjacency matrix of $A_{2t}$. From the first description we
obtain
\[
  \det H(z) = (-1)^{rt}\bigl(\det M(z)\bigr)^2 = (-1)^{rt}Z(z)^2.
\]
From the second, diagonalizing $L$ and pairing its opposite eigenvalues
$\pm x_j$ gives
\[
  \det H(z)
  = \prod_{j=1}^t \det(x_j I_r + zB)\det(-x_j I_r + zB).
\]
Because $G$ is bipartite, negating the coordinates on one color class
conjugates $B$ to $-B$. Hence
$\det(x_j I_r + zB)=\det(x_j I_r - zB)$ and
$\det(-x_j I_r + zB)=(-1)^r\det(x_j I_r - zB)$, which yields
\[
  \det H(z)
  = (-1)^{rt}\left(\prod_{j=1}^t \det(x_j I_r - zB)\right)^2.
\]
Thus the polynomials $Z(z)$ and $\prod_{j=1}^t\det(x_j I_r - zB)$ in $\R[z]$
have the same square, so they agree up to a global sign. At $z=0$, both take
the value $1$ (the latter by \eqref{eq:xprod}), so they are identically
equal. Setting $z=1$ proves the first identity in \eqref{eq:products}.

To obtain the second identity, set $z=1$ and diagonalize $B$ in
$L\otimes I_r + I_{2t}\otimes B$. Each eigenvalue $\lambda$ of $B$
contributes a block $\lambda I_{2t}+L$. Since $A_{2t}$ is bipartite, $L$ is
similar to $-L$, so
$\det(\lambda I_{2t}+L)=\det(\lambda I_{2t}-L)=P_{A_{2t}}(\lambda)=u_n(\lambda)$.
Therefore $\det H(1)=\prod_\lambda u_n(\lambda)$, and taking absolute values
gives the second identity in \eqref{eq:products}.
\end{proof}

We use the first formula in \eqref{eq:products} to compute the signed counts
in Table~\ref{tab:ade}. To prove the boundedness criterion, we use the
second formula, which has exactly $r$ factors for every $n$.

\section{Boundedness and the ADE classification}\label{sec:ade}

\begin{proof}[Proof of the boundedness criterion in Theorem~\ref{thm:main}]
From the recurrence \eqref{eq:cheb-u}, the behavior of $u_n(\lambda)$ for
real $\lambda$ falls into three regimes:
\begin{enumerate}
  \item If $\abs{\lambda}<2$, write $\lambda=2\cos\theta$ with
    $0<\theta<\pi$; then by \eqref{eq:trig},
    \[
      \abs{u_n(\lambda)}
      = \left\lvert\frac{\sin(n\theta)}{\sin\theta}\right\rvert
      \le \frac{1}{\sin\theta}.
    \]
  \item If $\abs{\lambda}=2$, then $\abs{u_n(\pm 2)}=n$.
  \item If $\abs{\lambda}>2$, write $\abs{\lambda}=s+s^{-1}$ with $s>1$; then
    \[
      \abs{u_n(\lambda)} = \frac{s^n-s^{-n}}{s-s^{-1}} \ge n.
    \]
\end{enumerate}

If every eigenvalue $\lambda$ of $B$ satisfies $\abs{\lambda}<2$, then the
second product in \eqref{eq:products} is bounded above by
$\prod_{\lambda} 1/\sin\theta_\lambda$ independently of $n$, so $(Z_G(n))$ is
bounded.

Conversely, suppose that $B$ has at least one eigenvalue with
$\abs{\lambda}\ge 2$. Passing from individual factors to the product in
\eqref{eq:products} requires care, because an oscillating factor
$u_n(\lambda)$ with $\abs{\lambda}<2$ can vanish periodically (for example,
$u_n(1)=0$ whenever $3\mid n$). To avoid such cancellations, let
$\lambda_1,\dots,\lambda_k$ be the eigenvalues of $B$ lying in $(-2,2)$
(counted with multiplicity), and write $\lambda_i=2\cos\theta_i$ with
$0<\theta_i<\pi$.

We claim that there exist arbitrarily large odd integers $n$ such that
$\abs{u_n(\lambda_i)}\ge 1/2$ for every $1\le i\le k$. If $k=0$, the claim is
vacuous; otherwise, set
$\delta=\frac{1}{4\pi}\min_{1\le i\le k}\sin\theta_i$ and partition the torus
$(\R/\Z)^k$ into finitely many boxes of side length at most $\delta$. By the
pigeonhole principle (as in Dirichlet's simultaneous approximation theorem),
some box contains infinitely many terms of the sequence
\[
  q\left(\frac{\theta_1}{\pi},\dots,\frac{\theta_k}{\pi}\right)
  \pmod{\Z^k},
  \qquad q=0,1,2,\dots.
\]
Taking differences $h=q'-q$ between indices in that box gives arbitrarily
large positive integers $h$ such that for each $i$, the distance from
$h\theta_i/\pi$ to $\Z$ is at most $\delta$, and hence the distance from
$2h\theta_i$ to $2\pi\Z$ is at most $2\pi\delta\le \frac{1}{2}\sin\theta_i$.
For $n=2h+1$, it follows that
\[
  \abs{\sin(n\theta_i)-\sin\theta_i}
  = \abs{\sin(\theta_i+2h\theta_i)-\sin\theta_i}
  \le 2\pi\delta
  \le \frac{1}{2}\sin\theta_i,
\]
whence $\abs{u_n(\lambda_i)}=\abs{\sin(n\theta_i)}/\sin\theta_i\ge 1/2$ for
all $1\le i\le k$.

For any such odd $n$, every eigenvalue with $\abs{\lambda}\ge 2$ contributes
at least $n$ to $\abs{Z_G(n)}^2$, so \eqref{eq:products} yields
\[
  \abs{Z_G(n)}^2 \ge n\cdot 2^{-k}.
\]
Since $n$ can be chosen arbitrarily large, the sequence $(Z_G(n))$ is
unbounded.

We conclude that $(Z_G(n))$ is bounded if and only if the spectral radius
of $B$ is less than $2$. By Smith's theorem~\cite{Smi70} (see also
\cite[Theorem~3.1.3]{BH12} and \cite[Chapter~6]{EGH11}), the connected graphs
with this property are precisely the simply laced Dynkin diagrams
$A_\ell$ ($\ell\ge 1$), $D_\ell$ ($\ell\ge 4$), $E_6$, $E_7$, and $E_8$.
\end{proof}

\section{Evaluation for types \texorpdfstring{$A$}{A} and \texorpdfstring{$D$}{D}}\label{sec:ad}

We now evaluate $Z_G(n)$ for the two infinite families. The case $n=1$ is
immediate, so fix an odd integer $n=2t+1\ge 3$.

Recall a standard recurrence for the characteristic polynomial of a graph
with a leaf: if $v$ is a vertex of degree $1$ in $G$ with unique neighbor
$w$, then Laplace expansion along the row and column of $v$ gives
\begin{equation}\label{eq:leaf}
  P_G(x) = x\,P_{G-v}(x) - P_{G-\{v,w\}}(x).
\end{equation}
For $D_{m+1}$ ($m\ge 3$), deleting one of the two leaves adjacent to the
branch vertex leaves $A_m$, while deleting both the leaf and the branch
vertex leaves $A_{m-2}\sqcup A_1$. Applying \eqref{eq:leaf} together with
$P_{A_{k-1}}=u_k$ and the identity $u_{m+1}-u_{m-1}=v_m$ (readily verified
from \eqref{eq:trig}) gives
\[
  P_{A_{m-1}}(x) = u_m(x),
  \qquad
  P_{D_{m+1}}(x) = x\,u_{m+1}(x) - x\,u_{m-1}(x) = x\,v_m(x).
\]
For every integer $m\ge 1$, define the trigonometric products
\begin{equation}\label{eq:sc}
  \begin{aligned}
    S_m(n) &= \prod_{j=1}^t u_m(x_j)
            = \prod_{j=1}^t \frac{\sin(m\pi j/n)}{\sin(\pi j/n)},\\
    C_m(n) &= \prod_{j=1}^t v_m(x_j)
            = \prod_{j=1}^t 2\cos\frac{m\pi j}{n},
  \end{aligned}
\end{equation}
with $S_m(1)=C_m(1)=1$. By Proposition~\ref{prop:prod} and \eqref{eq:xprod},
we have $Z_{A_{m-1}}(n)=S_m(n)$ for $m\ge 2$ and $Z_{D_{m+1}}(n)=C_m(n)$ for
$m\ge 3$. (We allow arbitrary $m\ge 1$ in \eqref{eq:sc} since $S_m$ and $C_m$
for small $m$ will also be needed in Section~\ref{sec:e}.)

Observe that shifting $m$ by $n$ multiplies each factor of $S_m(n)$ and
$C_m(n)$ by $(-1)^j$. Since
\[
  \prod_{j=1}^t (-1)^j
  = (-1)^{t(t+1)/2}
  = (-1)^{(n^2-1)/8}
  = \jac{2}{n}
\]
by the second supplement to quadratic reciprocity, both products satisfy the
shift identity
\begin{equation}\label{eq:shift}
  S_{m+n}(n) = \jac{2}{n}S_m(n),
  \qquad
  C_{m+n}(n) = \jac{2}{n}C_m(n).
\end{equation}

\subsection{Type \texorpdfstring{$A$}{A}}
We include a short proof of Theorem~\ref{thm:kkn} from \eqref{eq:sc}, as the
same calculation supplies the signs for type $D$. Let $d=\gcd(m,n)$. If
$d>1$, then $j=n/d$ satisfies $1\le j\le t$ and $\sin(m\pi j/n)=0$, so
$S_m(n)=0$, matching the Jacobi symbol.

Assume now that $d=1$, and suppose first that $m=2a$ is even. Using
$\prod_{j=1}^t 2\cos(\pi j/n)=1$ from~\eqref{eq:xprod} together with the
double-angle identity $\sin(2\theta)=2\sin\theta\cos\theta$, we obtain
\[
  S_{2a}(n) = \prod_{j=1}^t \frac{\sin(2\pi a j/n)}{\sin(2\pi j/n)}.
\]
Partition the nonzero elements of $\Z/n\Z$ into the $t$ unordered pairs
$\{j,-j\}$ with representatives $1\le j\le t$. Multiplication by $a$ on
$\Z/n\Z$ fixes $0$ and permutes these pairs. For each $1\le j\le t$, write
$aj\equiv \sigma_j \pi(j)\pmod n$ with $\pi\in S_t$ and
$\sigma_j\in\{\pm 1\}$, and let $e$ be the number of indices $j$ with
$\sigma_j=-1$. Since sine is odd, $S_{2a}(n)=(-1)^e$. On the other hand,
swapping two entire pairs $\{j,-j\}$ and $\{k,-k\}$ is an even permutation of
$\Z/n\Z$, so $(-1)^e$ equals the sign of the permutation $x\mapsto ax$ of
$\Z/n\Z$. By Zolotarev's lemma for the Jacobi symbol~\cite{Zol72}
(see~\cite[Theorem~1]{Szy11}), this sign is $\sjac{a}{n}$. Thus
$S_{2a}(n)=\sjac{a}{n}$.

If $m$ is odd, then $m+n$ is even, and \eqref{eq:shift} gives
\[
  S_m(n)
  = \jac{2}{n}S_{m+n}(n)
  = \jac{2}{n}\jac{(m+n)/2}{n}
  = \jac{m+n}{n}
  = \jac{m}{n}.
\]
This establishes the type $A$ row of Table~\ref{tab:ade}.

\subsection{Type \texorpdfstring{$D$}{D}}
Let $d=\gcd(m,n)$ and $N=n/d$. Suppose first that $m=2a$ is even; since $n$
is odd, we have $\gcd(a,n)=d$. The endomorphism $x\mapsto ax$ of $\Z/n\Z$ has
kernel $N\Z/n\Z$ of order $d$ and image $d\Z/n\Z\cong\Z/N\Z$. Grouping the
nonzero elements of $\Z/n\Z$ into pairs $\{j,-j\}$ ($1\le j\le t$) as above:
\begin{itemize}
  \item exactly $(d-1)/2$ pairs lie in the kernel, and each contributes
    $2\cos(0)=2$ to $C_{2a}(n)$;
  \item each of the $(N-1)/2$ nonzero pairs $\{dk,-dk\}$ in the image has
    exactly $d$ pairs in its preimage, and because cosine is even, every such
    pair contributes $2\cos(2\pi dk/n)=2\cos(2\pi k/N)$.
\end{itemize}
Consequently,
\begin{equation}\label{eq:cos-red}
  C_{2a}(n)
  = 2^{(d-1)/2}\left(\prod_{k=1}^{(N-1)/2} 2\cos\frac{2\pi k}{N}\right)^d
  = 2^{(d-1)/2}\,C_2(N)^d.
\end{equation}
For $N\ge 3$, the double-angle formula and the type $A$ evaluation give
\[
  C_2(N)
  = \prod_{k=1}^{(N-1)/2}\frac{\sin(4\pi k/N)}{\sin(2\pi k/N)}
  = \frac{S_4(N)}{S_2(N)}
  = \frac{\sjac{2}{N}}{\sjac{1}{N}}
  = \jac{2}{N},
\]
and the same holds for $N=1$ since both sides equal $1$. As $d$ is odd,
$C_2(N)^d=\sjac{2}{N}$, so $C_{2a}(n)=2^{(d-1)/2}\sjac{2}{n/d}$.

When $m$ is odd, $m+n$ is even with $\gcd(m+n,n)=d$. Applying
\eqref{eq:shift} gives
\[
  C_m(n)
  = \jac{2}{n}C_{m+n}(n)
  = 2^{(d-1)/2}\jac{2}{n}\jac{2}{n/d}
  = 2^{(d-1)/2}\jac{2}{d}.
\]
This proves the type $D$ row of Table~\ref{tab:ade}. Notice how, for even
$m=2a$, the exact same pairs in $\ker(x\mapsto ax)$ that force the sine
product $S_m(n)$ to vanish are what produce the power of $2$ in $C_m(n)$.

\section{Evaluation for types \texorpdfstring{$E_6$}{E6}, \texorpdfstring{$E_7$}{E7}, and \texorpdfstring{$E_8$}{E8}}\label{sec:e}

Fix a positive odd integer $n=2t+1$ and write $p_\ell=P_{E_\ell}$ for
$\ell=6,7,8$. By Proposition~\ref{prop:prod}, we need to compute the product
of $p_\ell(x_j)$ over $1\le j\le t$. The following factorizations reduce
this computation to the sine and cosine products evaluated in
Section~\ref{sec:ad}.

\begin{lemma}\label{lem:exceptional}
We have
\begin{equation}\label{eq:ep}
  p_6 = u_3\,\frac{v_6}{v_2},
  \qquad
  p_7 = x\,\frac{v_9}{v_3},
  \qquad
  p_8 = x\,\frac{v_{15}}{v_5\,v_3}.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:trig}, we have $v_{3b}=v_b(v_{2b}-1)$. Taking $b=2,3,5$,
respectively, we see that it suffices to prove
\[
  p_6 = u_3(v_4-1),
  \qquad
  p_7 = x(v_6-1),
  \qquad
  v_3\,p_8 = x(v_{10}-1).
\]
Applying the leaf recurrence~\eqref{eq:leaf} at the endpoint of a longest
arm of each diagram gives
\begin{equation}\label{eq:erec}
  p_6 = x\,P_{D_5}-P_{A_4},
  \qquad
  p_7 = x\,p_6-P_{D_5},
  \qquad
  p_8 = x\,p_7-p_6.
\end{equation}
By \eqref{eq:trig}, we have $v_a v_b=v_{a+b}+v_{a-b}$ for $a\ge b$, as well
as $x^2=v_2+2$, $u_3=v_2+1$, and $u_5=v_4+v_2+1$. Substituting
$P_{D_5}=x v_4$ and $P_{A_4}=u_5$ into \eqref{eq:erec}, we obtain
\begin{align*}
  p_6 &= x^2 v_4 - u_5 = (v_2+2)v_4 - (v_4+v_2+1) = v_6+v_4-1 = u_3(v_4-1),\\
  p_7 &= x(p_6 - v_4) = x(v_6-1),\\
  p_8 &= x^2(v_6-1) - p_6 = v_8+v_6-v_2-1.
\end{align*}
For the third identity, we multiply the last expression by $v_3$ to obtain
\[
  v_3\,p_8
  = (v_{11}+v_5)+(v_9+v_3)-(v_5+v_1)-v_3
  = v_{11}+v_9-v_1
  = x(v_{10}-1). \qedhere
\]
\end{proof}

Since $n$ is odd, $2kj$ cannot be an odd multiple of $n$. Thus
$v_k(x_j)=2\cos(k\pi j/n)$ is nonzero for all $k\ge 1$ and $1\le j\le t$.
Multiplying the identities in Lemma~\ref{lem:exceptional} over $j$ and
using \eqref{eq:xprod} and Proposition~\ref{prop:prod}, we obtain
\[
  Z_{E_6}(n) = \frac{S_3(n)\,C_6(n)}{C_2(n)},
  \qquad
  Z_{E_7}(n) = \frac{C_9(n)}{C_3(n)},
  \qquad
  Z_{E_8}(n) = \frac{C_{15}(n)}{C_5(n)\,C_3(n)}.
\]
By Section~\ref{sec:ad}, for odd $m$ the value
$C_m(n)=2^{(d-1)/2}\sjac{2}{d}$ depends only on $d=\gcd(m,n)$. The five
values needed here are:
\[
  \begin{tabular}{@{}crrrrr@{}}
    \toprule
    $d$ & $1$ & $3$ & $5$ & $9$ & $15$\\
    \midrule
    $2^{(d-1)/2}\sjac{2}{d}$ & $1$ & $-2$ & $-4$ & $16$ & $128$\\
    \bottomrule
  \end{tabular}
\]

\smallskip
\noindent\textit{Type $E_6$.}
If $3\mid n$, then $S_3(n)=0=\sjac{3}{n}$. If $3\nmid n$, then
$\gcd(6,n)=\gcd(2,n)=1$, so $C_6(n)=\sjac{2}{n}=C_2(n)$ by
\eqref{eq:cos-red}, and the cosine factors cancel. In both cases,
$Z_{E_6}(n)=S_3(n)=\sjac{3}{n}$.

\smallskip
\noindent\textit{Type $E_7$.}
If $9\nmid n$, then $\gcd(9,n)=\gcd(3,n)$, so $C_9(n)=C_3(n)$ and
$Z_{E_7}(n)=1$. If $9\mid n$, then $Z_{E_7}(n)=16/(-2)=-8$.

\smallskip
\noindent\textit{Type $E_8$.}
If $3\nmid n$, then $\gcd(3,n)=1$ and $\gcd(15,n)=\gcd(5,n)$, so $C_3(n)=1$
and $C_{15}(n)=C_5(n)$, giving $Z_{E_8}(n)=1$. The same holds if $5\nmid n$.
If $15\mid n$, then $Z_{E_8}(n)=128/((-4)(-2))=16$.

\smallskip
This completes the proof of Theorem~\ref{thm:main}.

\begin{remark}
The factorizations \eqref{eq:ep} can also be read off from the Coxeter
exponents. The eigenvalues of the adjacency matrix of a simply laced Dynkin
diagram with Coxeter number $h$ are $2\cos(e_i\pi/h)$, where
$e_1,\dots,e_\ell$ are its exponents. For $E_6$ ($h=12$, exponents
$1,4,5,7,8,11$), $E_7$ ($h=18$, exponents $1,5,7,9,11,13,17$), and $E_8$
($h=30$, exponents $1,7,11,13,17,19,23,29$), the quotients in \eqref{eq:ep}
are inclusion--exclusion expressions over the roots
$2\cos((2r+1)\pi/(2k))$ of $v_k$ (together with the roots
$2\cos(\pi/3),2\cos(2\pi/3)$ of $u_3$ for $E_6$).
\end{remark}

\begin{example}
The cancellation for $E_8$ is already dramatic at its first exceptional
height $n=15$ (fourteen layers). A direct transfer-matrix computation shows
that $E_8\mathbin{\square} A_{14}$ has $4\,409\,665\,012\,172$ perfect
matchings in total; the difference between the positive and negative counts
is
\[
  2\,204\,832\,506\,094 - 2\,204\,832\,506\,078 = 16.
\]
\end{example}

\section{At the affine threshold: the diagram \texorpdfstring{$\widetilde E_8$}{E8-tilde}}\label{sec:affine}

To see what happens as soon as we cross the boundary of the ADE
classification, extend the longest arm of $E_8$ by a single edge to obtain
the affine Dynkin diagram $\widetilde E_8$:
\[
\begin{tikzpicture}[x=24pt,y=18pt,baseline=(current bounding box.center)]
  \draw (0,0)--(6,0) (2,0)--(2,-1);
  \draw[dashed] (6,0)--(7,0);
  \foreach \i/\v in {0/2,1/4,2/6,3/5,4/4,5/3,6/2,7/1}{
    \fill (\i,0) circle (1.75pt) node[above=1.5pt] {$\v$};
  }
  \fill (2,-1) circle (1.75pt) node[below=1.5pt] {$3$};
\end{tikzpicture}
\]
The integers shown on the vertices are the coefficients of the minimal null
root of $\widetilde E_8$: at every vertex, the sum of the neighboring labels
equals twice its own label, so $2$ (and by bipartiteness, $-2$) is an
eigenvalue of the adjacency matrix of $\widetilde E_8$.

\begin{proposition}
For every positive odd integer $n$,
\[
  Z_{\widetilde E_8}(n) = (-1)^{(n-1)/2}\,n\,\jac{15}{n}.
\]
\end{proposition}

\begin{proof}
The case $n=1$ holds immediately, so take $n=2t+1\ge 3$. Applying
\eqref{eq:leaf} at the newly added leaf and substituting the expressions for
$p_7$ and $p_8$ from Section~\ref{sec:e}, we find
\[
  P_{\widetilde E_8}(x)
  = x\,p_8 - p_7
  = x(v_8+v_6-v_2-1) - x(v_6-1)
  = x(v_8-v_2).
\]
At $x=2\cos\theta$, the sum-to-product formula gives
\[
  v_8(x)-v_2(x)
  = 2\cos(8\theta)-2\cos(2\theta)
  = -4\sin(5\theta)\sin(3\theta)
  = (x^2-4)\,u_3(x)\,u_5(x),
\]
since $-4\sin^2\theta=4\cos^2\theta-4=x^2-4$. Hence
$P_{\widetilde E_8}(x)=x(x^2-4)\,u_3(x)\,u_5(x)$.

Evaluating via Proposition~\ref{prop:prod}, we use \eqref{eq:xprod} and the
identity $\prod_{j=1}^t(4-x_j^2)=u_n(2)=n$ to obtain
\begin{align*}
  Z_{\widetilde E_8}(n)
  &= \left(\prod_{j=1}^t(x_j^2-4)\right) S_3(n)\,S_5(n)\\
  &= (-1)^t\,n\,\jac{3}{n}\jac{5}{n}
   = (-1)^{(n-1)/2}\,n\,\jac{15}{n}. \qedhere
\end{align*}
\end{proof}

This formula concretely illustrates the subtlety addressed in
Section~\ref{sec:ade}. Although $\widetilde E_8$ has eigenvalues $\pm 2$, the
signed count $Z_{\widetilde E_8}(n)$ still vanishes whenever $3\mid n$ or
$5\mid n$ because of the oscillating factors $u_3$ and $u_5$. Along every odd
height $n$ coprime to $15$, however, attaching a single edge to $E_8$ jumps
$\abs{Z_G(n)}$ from $1$ to $n$. More generally, the spectral product formula
\eqref{eq:products} shows that any affine Dynkin diagram (spectral radius $2$)
grows linearly along suitable subsequences of odd heights, whereas any
connected bipartite graph of spectral radius greater than $2$ grows
exponentially along subsequences avoiding cancellations.

\end{document}